\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,hyperref}
\hypersetup{hidelinks,pdftitle={Asymptotic Spectral Theory of Spacetime I},pdfauthor={Hsi-Che Zhou}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\D}{\Delta}
\newcommand{\R}{\mathbb R}
\title{Asymptotic Spectral Theory of Spacetime I:\\ Mathematical Foundations and Dynamics}
\author{Hsi-Che Zhou}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We propose Asymptotic Spectral Theory of Spacetime (ASTS), a foundational mathematical framework in which effective causal geometry is constructed from asymptotic conversion orders. Under the stated semiring hypotheses, logarithmic spectral observables generate the ordered function space $C(\Delta,\mathbb R)$ by uniform completion, where $\Delta$ is the asymptotic spectrum. Finite-dimensional unital sectors $W$ determine proper cones $C_W=\{w\in W:w\geq0\}$ and compatible convex reconstructions. We establish convex-body approximation by finite logarithmic probes, including a realization using fixed-order complex tensors. The characteristic integral $Z_C$ defines a normalized proper-time functional $F(v)=(Z_C(e)/Z_C(v))^{1/\dim W}$ for $C=C_W$ and a chosen interior reference vector $e$, inducing a Lorentz--Finsler fundamental tensor. We investigate the compatibility of quadratic causal geometry, positive reduction and scalar hyperbolic propagation, and quantify the obstruction to positive reduction in the Lorentzian case. Additional variational assumptions yield shape dynamics, a finite-mode field model and collisionless matter coupling, with harmonic stiffness and susceptibility formulas. The framework distinguishes algebraic consequences, geometric constructions and effective dynamical hypotheses. It does not derive spacetime dimension, Einstein dynamics or an empirically established identification of conversion order with physical causality.
\end{abstract}
\section{Introduction}
Asymptotic comparison provides an order on algebraic objects, while causal geometry requires an order on tangent directions. We call the proposed framework Asymptotic Spectral Theory of Spacetime (ASTS). Its organizing hypothesis is that effective causal geometry may be represented by finite-dimensional sectors of an asymptotic spectral function space. This is a mathematical proposal for spacetime structure, not an experimentally established physical principle. The starting point is the asymptotic spectral duality of Strassen \cite{strassen}. The characteristic integral of a proper convex cone, in the tradition of Vinberg \cite{vinberg}, then supplies a distinguished homogeneous functional once a finite-dimensional sector and a reference vector have been chosen. Neither the sector nor its physical interpretation is forced by the algebraic axioms.

The construction has three layers. First, logarithmic observables yield a complete ordered function space and a compatible family of finite-dimensional convex geometries. Second, characteristic geometry supplies proper time, a fundamental tensor and a dual Hamiltonian structure, with rigidity and reduction obstructions in the Lorentzian case. Third, additional variational choices define effective shape and field equations and a collisionless matter coupling. The volume-product potential uses the classical Blaschke--Santal\'o inequality; the geometric background is described in \cite{schneider}. The dynamical statements are restricted to the hypotheses of their respective models. In particular, no derivation of Einstein dynamics or of spacetime dimension is claimed.

\subsection{Relation to existing mathematical physics}
The cone-based construction must be distinguished from affine sphere relativity \cite{minguzzi}, which reconstructs Lorentz--Finsler geometry from cone distributions and volume through hyperbolic affine spheres. In contrast, the characteristic integral used here need not have vanishing mean Cartan torsion on a general cone. The algebraic input and the constraints on finite-dimensional reduction are the focus of the present framework. Homogeneous non-Lorentzian examples are also known in affine sphere relativity \cite{minguzzi2}. The shape evolution is related to the volume-preserving centro-affine normal flows of Ivaki and Stancu \cite{ivaki}; the field estimates use the hyperboloidal method of LeFloch and Ma \cite{lefloch}. These are established ingredients rather than claims of priority.

The specific contributions studied here are the realization of convex sections by logarithmic spectral probes, the joint obstruction to positive reduction and quadratic causal geometry, and a finite-dimensional effective model combining shape stiffness with harmonic matter susceptibility. The appendices give supplementary algebraic results and regularity arguments. A comprehensive priority comparison is not claimed. The contribution of this paper is the systematic connection of these structures, together with the specific results proved under the stated hypotheses; the classical ingredients themselves are not asserted to be new.

\subsection{Logical architecture of ASTS}
The framework has three distinct levels of commitment. At the algebraic level, spectral duality and the semiring hypotheses imply the logarithmic representation and completion. At the geometric level, a chosen unital sector, reference vector and, for local spacetime geometry, a smooth cone field define the characteristic geometry. At the dynamical level, a configuration metric, potential, propagation background and matter action are additional model inputs. Results at the latter two levels are conditional on these inputs. The universality of convex approximation makes the selection of a physically relevant sector a substantive problem rather than an automatic consequence of spectral duality.

\section{Scope and algebraic assumptions}
Let $S$ be a commutative preordered semiring with zero and unit, with compatible addition and multiplication and the usual Strassen hypotheses. We assume its asymptotic spectrum $\D$ is nonempty and compact in the pointwise topology, that every nonzero object has strictly positive evaluation, and that asymptotic comparison satisfies the Strassen duality
\begin{equation} A\lesssim B\quad\Longleftrightarrow\quad \phi(A)\leq\phi(B)\quad(\phi\in\D).\end{equation}
Here $\phi$ ranges over monotone unital semiring homomorphisms into the nonnegative reals. These assumptions hold in the standard Strassen setting; they are not new physical laws. The relation $A\lesssim B$ means that $A^{\otimes N}\preceq k_N B^{\otimes N}$ for a sequence of positive integers with $\log k_N=o(N)$. The interpretation of this order as physical causality is an additional hypothesis.
\section{Logarithmic spectral representation}
Write $X_A=\log\phi(A)$ as a continuous function on $\D$. For nonzero objects,
\begin{equation} X_{A\otimes B}=X_A+X_B,\qquad X_{A\oplus B}=\log(e^{X_A}+e^{X_B}).\end{equation}
The quotient by mutual asymptotic comparison embeds faithfully as an ordered semiring in the nonnegative continuous functions via exponentiation (with zero mapped to zero). In particular the representation does not recover the original finite-resource preorder.
\begin{proposition}[Spectral distance and order]\label{dist}
For $h=X_B-X_A$, set $U=\max h$, $L=\min h$, $\tau=(U+L)/2$ and $\sigma=(U-L)/2$. Then $\|h\|_\infty=|\tau|+\sigma$ and $A\lesssim B$ iff $\tau\geq\sigma$. The distance $\|X_B-X_A\|_\infty$ is a metric on nonzero asymptotic equivalence classes, invariant under common tensor multiplication and homogeneous under common integer tensor powers.
\end{proposition}
\begin{proof}The extremal values give the norm identity and $L=\tau-\sigma$. The order follows from duality. The remaining statements follow from the norm axioms and additivity of logarithms.\end{proof}
For a rational conversion cost measured in base two, allow $p\in\mathbb Z,q\in\mathbb N_{>0}$ and interpret negative powers of two by moving them to the other side. The infimum of $p/q$ with $A^{\otimes q}\lesssim 2^p B^{\otimes q}$ equals $\max_\phi\log_2(\phi(A)/\phi(B))$, by duality and density of the rationals.
\begin{theorem}[Lattice completion]\label{completion}
The uniform closure of the rational linear span of logarithmic spectral functions is $C(\D,\R)$.
\end{theorem}
\begin{proof}Every rational linear combination can be written as $q^{-1}(X_A-X_B)$ by combining tensor products. Constants are dense among constants since $X_2=\log 2$. The closure is a real linear space. For $f=q^{-1}(X_A-X_B)$ and $g=q^{-1}(X_C-X_D)$, the function
\begin{equation}\frac{X_{(A\otimes D)^{\otimes N}\oplus(C\otimes B)^{\otimes N}}-N X_{B\otimes D}}{Nq}\end{equation}
converges uniformly to $\max(f,g)$, with error at most $\log 2/(Nq)$. Thus the closure is a lattice, also closed under minima by negation. The functions separate distinct homomorphisms by definition. The lattice Stone--Weierstrass theorem completes the proof.\end{proof}
More generally, the logarithm of a sum of $k$ tensor powers divided by $N$ approximates the maximum of the $k$ logarithmic functions with uniform error at most $\log k/N$. Suprema and infima describe common upper and lower bounds in the completed pointwise order, not necessarily in the original semiring.
\section{Finite-dimensional causal geometry and reconstruction}
Let $W\subset C(\D,\R)$ be finite dimensional and contain the constant $1$. The cone $C_W=\{w\in W:w\geq0\}$ is closed, pointed and has $1$ in its interior. Its normalized dual section is $K_W=\{\ell\in C_W^*: \ell(1)=1\}$. It is compact: positivity implies $|\ell(w)|\leq\|w\|_\infty$.
\begin{theorem}[Convex reconstruction]\label{conv}
Writing $\pi_W(\phi)=\operatorname{ev}_\phi|_W$, one has $K_W=\operatorname{conv}\pi_W(\D)$.
\end{theorem}
\begin{proof}Evaluations are positive and normalized. If a point of $K_W$ lies outside their compact convex hull, strict separation yields $w\in W$ and $a\in\R$ with $\ell(w)<a\leq w(\phi)$ for every $\phi$. Then $w-a1\in C_W$ but $\ell(w-a1)<0$, a contradiction.\end{proof}
\begin{theorem}[Compatible geometries]\label{inverse}
The inverse limit of $K_W$ over all finite-dimensional unital subspaces, with restriction maps, is naturally affinely homeomorphic to the space of regular Borel probability measures on $\D$. Its extreme points recover $\D$.
\end{theorem}
\begin{proof}A compatible family defines a functional on each $f\in C(\D)$ by evaluating in any subspace containing $1,f$. Compatibility and directedness give well-definedness and linearity. The functional is positive, normalized and bounded by the uniform norm. Riesz--Markov representation gives a unique probability measure. Conversely integration defines a compatible family. Weak-star compactness and the Hausdorff property establish the homeomorphism. The extreme probability measures are exactly Dirac measures: a non-Dirac measure has a Borel set of intermediate measure and decomposes into its two normalized restrictions. Dirac measures are extreme by positivity.\end{proof}
With the labels $X_A$ retained, these geometries recover the asymptotic quotient: comparison of $A,B$ is membership of $X_B-X_A$ in the cone of $\operatorname{span}(1,X_A,X_B)$. Without labels the reconstruction only recovers the spectral space.
\section{Characteristic proper time}
For a proper closed full-dimensional cone $C\subset\R^n$ and $e\in\operatorname{int}C$, define
\begin{equation}Z_C(v)=\int_{C^*}e^{-\ell(v)}\,d\ell,\qquad F(v)=(Z_C(e)/Z_C(v))^{1/n}.\end{equation}
The integral is finite and smooth in the interior: on compact interior sets $\ell(v)\geq c\|\ell\|$ for a uniform $c>0$. It is homogeneous of degree $-n$, so $F$ is homogeneous of degree one. The Lebesgue normalization cancels.
\begin{theorem}[Strict transverse concavity]\label{concave}
$F$ is concave, with Hessian strictly negative on directions not proportional to $v$. Consequently $F(v+w)\geq F(v)+F(w)$, with equality only on common rays.
\end{theorem}
\begin{proof}Polar integration gives $Z_C(v)=\Gamma(n)I$, where $I=\int_\Omega\ell(v)^{-n}d\omega$ over unit directions in $C^*$. For a direction $u$, write $J=\int_\Omega\ell(u)\ell(v)^{-n-1}d\omega$ and $K=\int_\Omega\ell(u)^2\ell(v)^{-n-2}d\omega$. Differentiation gives
\begin{equation}D_u^2 I^{-1/n}=(n+1)I^{-1/n-2}(J^2-IK).\end{equation}
Cauchy--Schwarz gives the sign; equality forces $\ell(u)/\ell(v)$ constant on an open set of dual directions, hence $u$ proportional to $v$. Homogeneity and concavity imply the reverse triangle inequality and its equality case.\end{proof}
At any boundary point $v_0$, choose nonzero $\ell_0\in C^*$ with $\ell_0(v_0)=0$. Infinitely many disjoint translates of a fixed interior ball of $C^*$ along positive multiples of $\ell_0$ give identical positive integrals at $v_0$. Thus $Z_C(v_0)=\infty$, and Fatou's lemma gives $F(v)\to0$ as interior $v\to v_0$.
The fundamental tensor $g=-D^2(F^2)/2$ has Lorentzian signature: on $\ker DF$ it equals $-F D^2F>0$, whereas $g(v,v)=-F^2$ and $g(v,u)=0$ for $DF(u)=0$. Under a linear isomorphism $L$, change of variables gives $F_{LC,Le}(Lv)=F_{C,e}(v)$.
For the standard Lorentz cone and $e=(1,0)$, invariance under determinant-one Lorentz transformations and homogeneity give $F(t,x)=\sqrt{t^2-|x|^2}$. For the positive orthant with $e=(1,\ldots,1)$, direct integration gives $F(v)=(\prod_i v_i)^{1/n}$.
\section{Spectral information geometry}
Put $\Psi=\log Z_C$, and let $\mu_v$ be the probability measure with density $e^{-\ell(v)}/Z_C(v)$ on the dual cone. Write $b=\mathbb E_v\ell$, $H=\operatorname{Cov}_v(\ell)$ and $T=\mathbb E_v[(\ell-b)^{\otimes3}]$. Differentiation under the integral yields $D\Psi=-b$, $D^2\Psi=H$, $D^3\Psi=-T$. The covariance is positive definite because the density has full-dimensional support. Homogeneity gives $H(v,\cdot)=b$, $b(v)=n$. Consequently
\begin{equation}g=\frac{F^2}{n}(H-2b\otimes b/n).\end{equation}
Define the Cartan tensor $\mathcal C=-D^3F^2/4$. Direct differentiation gives
\begin{equation}\mathcal C=-\frac{F^2}{2n}\mathcal A,\quad
\mathcal A=T-\frac2n\operatorname{Sym}(H\otimes b)+\frac4{n^2}b^{\otimes3},\end{equation}
where the symmetrization is the sum of three terms. Homogeneity gives $\mathcal A(v,\cdot,\cdot)=0$. The scalar $a_C=\|\mathcal A\|_H^2$ is invariant under simultaneous linear coordinate changes and positive rescaling of $v$: the covariance scales with degree $-2$ and the third cumulant with degree $-3$. Thus $\sup_{[v]}a_C/(1+a_C)$ is a bounded invariant, zero exactly when the Cartan tensor vanishes identically. No regularity of this supremum as a shape functional is asserted.

The projectivized interior carries the positive metric
\begin{equation}h_{[v]}([u],[w])=\frac1n H_v(P_vu,P_vw),\qquad P_vu=u-\frac{b(u)}n v.\end{equation}
Here tangent representatives are understood to scale together with $v$. The formula is independent of the representative by homogeneity and annihilation of radial directions. For the Lorentz cone, writing $Q(v)=B(v,v)$ for the Lorentz quadratic form of positive timelike sign, $\Psi=\mathrm{const}-(n/2)\log Q$. On $Q=1$, tangent vectors satisfy $B(v,u)=0$, so $h=-B$ on the tangent space. This is the hyperboloid metric of sectional curvature $-1$.
\begin{proposition}[Mean Cartan criterion]
The mean Cartan covector $I_i=g^{jk}\mathcal C_{ijk}$ vanishes identically iff $\det D^2\Psi=c e^{2\Psi}$ for a positive constant $c$. Every homogeneous proper cone satisfies this condition.
\end{proposition}
\begin{proof}The determinant lemma and $b^TH^{-1}b=n$ give $\det g=-F^{2n}\det H/n^n$. Since $\mathcal C_{ijk}=\partial_i g_{jk}/2$, $I=\tfrac12 d\log(\det H/Z_C^2)$. The interior is connected. For a cone automorphism $L$, change of variables gives $Z_C(Lv)=|\det L|^{-1}Z_C(v)$ and $H(Lv)=L^{-T}H(v)L^{-1}$. Their determinant ratio is invariant, hence constant when the group acts transitively.\end{proof}
The mean condition is weaker than full Cartan vanishing: the orthant has $\det H=Z_C^2$ but its geometric-mean proper time is not quadratic for $n\ge3$. These identities relate the characteristic construction to affine-sphere geometry; they do not establish priority over the existing affine differential geometry literature.
\section{Smooth cone fields and worldline geometry}
Let $M$ be a smooth manifold with a smooth family of proper cones in its tangent spaces, a smooth interior reference section and positive scale $a(x)$. Assume the characteristic integral depends smoothly on the base point. These are additional geometric hypotheses, not consequences of the semiring axioms. Define $\mathfrak F_x=a(x)F_x$ and $L=-\mathfrak F^2/2$. Its fiber Hessian $g$ is nondegenerate. The Euler--Lagrange equation is
\begin{equation}\ddot x^i+2G^i(x,\dot x)=0,\qquad
G^i=\tfrac12g^{ij}(L_{x^kv^j}v^k-L_{x^j}).\end{equation}
The action $-m\int\mathfrak F_x(\dot x)\,dt$ is invariant under increasing reparametrizations; on curves of constant proper-time speed its stationary equations agree with those of $L$. In a fixed cone, the straight segment maximizes proper time between timelike-separated endpoints by concavity and Jensen's inequality. Strict transverse concavity implies equality only for curves with velocity on a common ray almost everywhere.
\begin{theorem}[Dual proper time and Legendre map]
For $p\in\operatorname{int}C^*$ define $F^*(p)=\inf_{F(u)=1}p(u)$. The infimum is positive and attained at a unique $u$. The map $v\mapsto F(v)DF(v)$ is a smooth diffeomorphism between the two cone interiors, with inverse $p\mapsto F^*(p)u(p)$.
\end{theorem}
\begin{proof}The sublevel sets of $p$ in $C$ are compact, and the unit level of $F$ stays away from the boundary within each such set. Hence the minimum exists and is positive. If distinct minimizers existed, their midpoint would have $F>1$ by strict concavity, and rescaling would decrease $p$. At the minimum, Lagrange multipliers give $p=F^*(p)DF(u)$. Conversely concavity gives $DF(u)(w)\ge F(w)$ when $F(u)=1$, with equality only on its ray. Moreover $DF(u)=F(u)b/n$ lies in the dual interior by full support of the exponential measure. These facts give the stated inverse. The derivative of the map is $-g$, invertible everywhere, so the inverse is smooth.\end{proof}
With the positive momentum convention, the Hamiltonian associated with $F^2/2$ is $(F^*)^2/2$ by Euler homogeneity and the inverse map (not a convex Fenchel supremum). In the Lorentz case the mass shell is $p_0^2-|p_{\rm sp}|^2=m^2$ in normalized coordinates.
\section{Quantitative approximation of characteristic geometry}
For a full-dimensional compact convex body $K\subset\R^d$, set $C_K=\{(t,x):t+x\cdot z\ge0\ (z\in K)\}$ and $e=(1,0)$. Integrating on the dual cone using $(s,sz)$ with Jacobian $s^d$ gives
\begin{equation}Z_{C_K}(t,x)=d!\int_K(t+x\cdot z)^{-d-1}dz,\qquad
F_K=\left(\frac1{|K|}\int_K(t+x\cdot z)^{-d-1}dz\right)^{-1/(d+1)}.\end{equation}
The power mean bounds $F_K$ between the minimum and maximum of $t+x\cdot z$; Jensen also bounds it above by the value at the centroid.
\begin{theorem}[Interior geometric stability]
Suppose $rB\subset K$ and $d_H(K,K')\le\epsilon<r$. For any compact $D\subset\operatorname{int}C_K$ and integer $k\ge0$, for sufficiently small $\epsilon$,
\begin{equation}\|F_K-F_{K'}\|_{C^k(D)}\le C_{K,D,k}\epsilon.\end{equation}
Consequently the fundamental and Cartan tensors satisfy the same order of estimate on $D$ in every fixed derivative norm.
\end{theorem}
\begin{proof}Support functions differ by at most $\epsilon$ on the sphere. Since $h_K\ge r$, the support-function inclusion criterion gives $(1-\epsilon/r)K\subset K'\subset(1+\epsilon/r)K$. The symmetric difference therefore has volume $O(\epsilon)$ by the volume scaling formula. All velocity derivatives of the integrand are bounded uniformly on $D$ and the outer dilate, since the denominator has a strictly positive minimum there for small $\epsilon$. Integration over the symmetric difference and normalization by the volumes give the estimate for the integral and all derivatives. The integral has a uniform positive lower bound on $D$, allowing smooth composition with the negative power. The tensor estimates follow by differentiation.\end{proof}
If $K=\operatorname{conv}G(\Delta)$ and $K'=\operatorname{conv}G'(\Delta)$, then $d_H(K,K')\le\|G-G'\|_\infty$ by the support function formula. For a bounded projection $P$ onto a unital subspace, the conversion margin $\min(X_B-X_A)$ differs from $\min(PX_B-PX_A)$ by at most $\|X_A-PX_A\|_\infty+\|X_B-PX_B\|_\infty$.

For a base-dependent body with positive radial function $\rho(x,\theta)$, the characteristic integral can be evaluated on a fixed domain using $z=s\rho(x,\theta)\theta$, $0\le s\le1$, with Jacobian $s^{d-1}\rho^d$. Uniform convergence of radial functions and their base derivatives through order $k$, and corresponding convergence of the scale, imply convergence of the characteristic functions in those base derivatives and arbitrary fixed fiber derivatives on compact interior sets. For $k\ge2$ the spray and its first derivatives converge; hence local geodesic solutions converge by the ODE stability theorem, and the spray curvature converges by its expression in derivatives of the spray (including mixed and second fiber derivatives). Base derivative control cannot be replaced by pointwise approximation: the conformal factor $1+n^{-2}\sin(nx^1)$ converges in $C^1$ but its second derivative does not converge uniformly, and the scalar curvature of the corresponding conformal Minkowski metrics oscillates.

\section{Lorentzian rigidity and propagation}
Assume $K=-K$ is full dimensional. Its support function $h_K$ is a norm, and $C_K=\{(t,x):t\ge h_K(x)\}$. The following conditions are equivalent: $h_K$ obeys the parallelogram identity; it is induced by an inner product; $K$ is an ellipsoid; $C_K$ is linearly equivalent to the Lorentz cone; $F_K^2$ is quadratic; the full Cartan tensor vanishes. The first equivalence is the Jordan--von Neumann theorem. The support function determines the body uniquely, giving the second equivalence. An ellipsoid is a linear image of the ball, for which the characteristic integral gives the Lorentz proper time. Conversely a quadratic $F^2$ has Lorentzian Hessian and vanishes on the boundary, hence its positive component is the given cone. Vanishing third derivatives on the connected interior implies a quadratic polynomial, with lower-degree terms excluded by homogeneity. The symmetric section of a Lorentz cone is an ellipsoid: restricting its quadratic equation to $t=1$ gives a bounded ellipsoid, and central symmetry eliminates the linear term.

A nondegenerate scalar second-order hyperbolic principal symbol with one time direction has a quadratic characteristic cone and a dual quadratic propagation cone. Thus exact equality of its tangent propagation cone with $C_K$ is possible precisely for ellipsoids. This statement does not exclude systems, higher-order equations or nonquadratic dispersion. An isotropic wave speed $c\le 1/\max_{|x|=1}h_K(x)$ gives a propagation cone contained in $C_K$.

\begin{proposition}[First-order propagation obstruction]
Let $h_q(\theta)=1+q f(\theta)+O(q^2)$ for signed $q$ near zero. If a smooth family of quadratic propagation cones is contained in $C_{K_q}$ and agrees with it at zero, then the even function $f$ belongs to the sum of spherical harmonic spaces of degrees zero and two.
\end{proposition}
\begin{proof}Write the quadratic boundary as $a(q)t^2+2t b(q)\cdot\theta-\theta^TD(q)\theta=0$, with $a(0)=1,b(0)=0,D(0)=I$. Its positive root has derivative $-a'(0)/2-b'(0)\cdot\theta+\theta^TD'(0)\theta/2$. Containment means this root is at least $h_q(\theta)$. Equality at zero and the availability of both signs of $q$ force equality of derivatives. Evenness removes the degree-one term. Conversely each such tangent direction is realized by an ellipsoidal family; this does not assert matching for an arbitrary prescribed higher-order deformation.\end{proof}

\section{Reduction, projection constants and selection}
Let $W=\operatorname{span}\{1,G_1,\ldots,G_d\}$ with $\operatorname{conv}G(\Delta)=B^d$, $d\ge2$. Every point of the sphere belongs to $G(\Delta)$ by extremality and compactness. For a unit vector $a$, the distance from $|a\cdot G|$ to $W$ is exactly $1/2$: evaluation at antipodal pairs in the directions $a$ and a perpendicular unit vector bounds the error below by $\max(|1-b|,|b|)$ for any affine approximant with constant term $b$; the constant $1/2$ attains the bound.
\begin{theorem}[Optimal projection and positivity defect]
Among bounded linear projections $P:C(\Delta)\to W$, the minimum norm is
\begin{equation}\Pi_d=\int_{S^{d-1}}|1+d z_1|\,d\sigma(z),\end{equation}
where $\sigma$ is uniform probability measure. In dimension three this equals $5/3$. The minimum of $\sup_{0\le f\le1}\|(Pf)_-\|_\infty$ is $(\Pi_d-1)/2$.
\end{theorem}
\begin{proof}On the sphere, average a projection onto constants and linear functions over the orthogonal group. The averaged projection has no greater norm and is equivariant. The spherical harmonic decomposition, density of spherical polynomials and irreducibility of the harmonic spaces imply that the only such projection is the orthogonal harmonic truncation, with kernel $1+d z\cdot w$. Its norm is $\Pi_d$ by the total variation formula for a signed measure. To transfer the lower bound, extend $f$ from the sphere to the ball by $Ef(rz)=rf(z)+(1-r)\int f\,d\sigma$. This is a positive isometry preserving affine functions. Pull back along $G$, apply $P$, and identify the resulting affine function with its restriction to the sphere. The composite is a projection of norm at most $\|P\|$.
For the upper bound, lift $\sigma$ to a probability measure $\nu$ on $G^{-1}(S^{d-1})$ by positive Hahn--Banach extension of integration on the pullback of continuous sphere functions. Then $Pf(\phi)=\int(1+dG(\phi)\cdot G(\psi))f(\psi)d\nu(\psi)$ fixes affine functions by the first and second sphere moments. Its norm is at most $\Pi_d$ by convexity of the absolute-value integral on the ball. Finally $P1=1$ and $f\mapsto 2f-1$ identifies the interval $[0,1]$ with the unit ball of real continuous functions. Taking suprema of negative and positive parts, using $1-f$, gives $\|P\|=1+2\sup_{0\le f\le1}\|(Pf)_-\|_\infty$.\end{proof}
No positive unital projection exists, since $\Pi_d>1$. The defect concerns continuous functions, not necessarily individual logarithmic object observables. Also $\Pi_d\sim\sqrt{2d/\pi}$: represent a uniform sphere point by a normalized standard Gaussian vector; $\sqrt d z_1$ converges in distribution to a standard Gaussian and its second moment is one, giving uniform integrability.

\begin{proposition}[Nonlinear retractions]
For a finite-dimensional subspace $W$ of a real Banach space $E$, the infimum of Lipschitz constants of retractions onto $W$ equals the infimum of norms of bounded linear projections onto $W$.
\end{proposition}
\begin{proof}Given an $L$-Lipschitz retraction, restrict it to any finite-dimensional $V\supset W$ and smooth by convolution with a compactly supported probability kernel. The derivative has norm at most $L$, and on $W$ the smoothed map differs from the identity by a uniformly bounded amount. Average its derivative over a cube of side $2T$ in $W$. The restriction of this average to $W$ tends to the identity by the fundamental theorem of calculus along each coordinate and the boundary-to-volume ratio. A subsequential limit is a projection $V\to W$ of norm at most $L$. The finite intersection property in the product of compact balls $\prod_{x\in E}\{w\in W:\|w\|\le L\|x\|\}$ gives a simultaneous linear extension: every finite collection of linearity and identity constraints is satisfied by a projection on the finite span involved. The reverse inequality follows because linear projections are retractions.\end{proof}
For a constant-translation-equivariant retraction $R$ on $C(\Delta)$, define\[\eta=\sup_{f\le g,f\ne g}\frac{\|(R(f)-R(g))_+\|}{\|f-g\|}.\] For $a=\|f-g\|$, compare $f$ with $g+a1$ and $g$ with $f+a1$. Each ordered difference has norm at most $2a$, so $\|R(f)-R(g)\|\le(1+2\eta)a$. Thus $\eta\ge(\Pi_d-1)/2$, attained by the optimal linear projection. In particular a globally order-preserving constant-translation-equivariant retraction is impossible.

\subsection{Best approximation and intrinsic selection}
The best approximation set $\arg\min_{w\in W}\|f-w\|$ is nonempty compact convex by finite dimensionality and coercivity, and is equivariant under translation by $W$. The distance to $W$ is 1-Lipschitz. Hahn--Banach and Riesz representation give
\begin{equation}\operatorname{dist}(f,W)=\max_{\mu\perp W,\ \|\mu\|_{TV}\le1}|\int f\,d\mu|.\end{equation}
For $W=\operatorname{span}(1,G_i)$, Jordan decomposition rewrites this as half the maximum difference of expectations of $f$ over probability measures with equal $G$ barycenters. Indeed the positive and negative masses are equal and at most $1/2$; conversely half a difference of such probabilities is an admissible measure. On $S^2$, $f=(1-|z_3|)(z_1^2-z_2^2)$ has distance one to affine functions by evaluation at the two equatorial antipodal pairs, and every $cz_3$, $|c|\le1$, is a best approximant since $|f-cz_3|\le1$.

If $\Delta$ is connected, a finite-dimensional vector sublattice containing constants consists only of constants: a nonconstant $f$ has an interval in its range, and the positive parts $(f-a)_+$ for arbitrarily many distinct interior thresholds are linearly independent by their successive slope changes. Connectedness for any particular tensor spectrum is not assumed here.

There is no universal automorphism-invariant nonconstant finite-dimensional selection for all admissible semirings. Take $S=C(S^{d-1},\R_{>0})\cup\{0\}$ with pointwise operations and order, $d\ge3$. All homeomorphisms act by pullback. Its spectrum consists of evaluations: the logarithm of a monotone multiplicative character is additive on real continuous functions, fixes constants by rational squeezing, and is a positive normalized linear functional. Its representing probability measure is a point mass, since preservation of addition gives $\int\log(1+e^f)=\log(1+e^{\int f})$. Strict Jensen forces every continuous $f$ to be constant almost everywhere, hence the measure is a point mass. If a finite-dimensional invariant space contained a nonconstant $f$, choose arbitrarily many distinct points $p_i$ in an open set where $f$ differs from its value on another nonempty open set. For each $i$, a homeomorphism fixing all other points can move $p_i$ to a point with different $f$ value, using a path avoiding the other points and local isotopies. The differences of pullbacks with $f$ have a diagonal nonsingular evaluation matrix, contradicting finite dimension. This obstruction is universal, not a theorem about a particular tensor semiring.

Additional structure can select a sector. A compact symmetry group acting transitively on the unit sphere of an invariant inner product on $V$ forces the inherited norm to be Euclidean, by invariance and homogeneity. Irreducibility alone is insufficient (the signed permutation group preserves the cube). For $\Delta=S^{d-1}$ the constants and first spherical harmonics give the Lorentz sector. More generally a positive unital strongly continuous semigroup, self-adjoint on a compatible $L^2$ space, with constants as its zero eigenspace and an isolated first nonzero eigenspace $V$ of dimension $d$ consisting of continuous functions, selects $\R1\oplus V$. If the next spectral value is $\lambda_2>\lambda_1$, the spectral theorem gives $\|e^{\lambda_1t}(T_t-P_0)-P_1\|_{2\to2}\le e^{-(\lambda_2-\lambda_1)t}$. A direction-transitive symmetry on $V$ gives the Lorentz conclusion. Neither the semigroup nor its parameter is derived as physical time from the algebra.

\section{Spectral shape dynamics}
Let $K\subset\R^d$ be centrally symmetric, smooth and strictly convex with positive curvature, with support function $h$ on the unit sphere. Write $Q_h=\nabla_S^2h+hI$, $V=|K|$, $V^\circ=|K^\circ|$, and
\begin{equation} X=\frac{h^{-d-1}}{\det Q_h},\qquad d\mu=\frac{h\det Q_h}{dV}\,d\theta,\qquad Y=X/\mathbb E_\mu X.\end{equation}
The measure $\mu$ is a probability by the divergence theorem. Polar integration gives $V^\circ=d^{-1}\int h^{-d}d\theta=V\mathbb E_\mu X$. Define the shape potential
\begin{equation}\mathcal V(K)=-\log(VV^\circ/\omega_d^2).\end{equation}
The symmetric Blaschke--Santal\'o inequality gives nonnegativity and equality exactly at ellipsoids. This potential is a model choice, not a consequence of spectral duality.
\begin{proposition}[Volume-preserving descent]
For $b>0$, along any smooth solution of $\partial_\lambda\log h=-Y^b+\mathbb E_\mu Y^b$, volume is constant and
\begin{equation}\frac{d\mathcal V}{d\lambda}=-d\operatorname{Cov}_\mu(Y,Y^b)\le0.\end{equation}
Equality occurs precisely at ellipsoids.
\end{proposition}
\begin{proof}For a logarithmic variation $u$, the first variations are $\delta V=dV\mathbb E_\mu u$ and $\delta V^\circ=-dV\mathbb E_\mu Xu$. Substitute the flow. The covariance is half the expectation of $(Y-Y')(Y^b-Y'^b)$ for independent copies, hence is nonnegative and vanishes exactly for constant $Y$. Constant centro-affine curvature characterizes ellipsoids by the classical compact affine sphere rigidity theorem.\end{proof}
The unnormalized variant $\partial_\lambda\log h=-X^b+\mathbb E X^b$ differs by a positive time change and has dissipation $-d\operatorname{Cov}(X,X^b)/\mathbb E X$. For comparison, the volume-preserving $p$-flow of Ivaki and Stancu \cite{ivaki} has the logarithmic support speed of this unnormalized variant with $b=p/(d+p)$, up to a positive time change associated with volume normalization. Their smooth subsequential convergence modulo $SL(d)$ holds for $d>2$ and $1\le p<d/(d-2)$ under their smoothness and symmetry hypotheses, corresponding to $1/(d+1)\le b<1/(d-1)$. This does not establish convergence for the $b=1$ model used below.
\begin{proposition}[Gradient structure and covariance]
On the fixed-volume tangent space $\mathbb E_\mu u=0$, put $c=(\mathbb E Y^b)^{1/b}$ and
\begin{equation} W_b(y)=\frac{y-c}{y^b-c^b},\qquad \widehat G^{(b)}(u,v)=d\mathbb E_\mu[W_b(Y)uv],\end{equation}
with the quotient extended continuously at $c$. The normalized flow is the negative gradient flow of $\mathcal V$ for this positive metric. Both the metric and normalized flow are equivariant under invertible linear maps (between the corresponding volume leaves).
\end{proposition}
\begin{proof}The first variation on the volume leaf is $d\mathbb E(Yu)$. Pairing $Y^b-\mathbb E Y^b$ with $u$ in the metric gives $d\mathbb E[(Y-c)u]=d\mathbb E(Yu)$. For $A\in GL(d)$, the normal map is $T_A\theta=A^{-T}\theta/|A^{-T}\theta|$. The support transforms by $h_{AK}(T_A\theta)=h_K(\theta)/|A^{-T}\theta|$. The surface area element transforms by $|\det A||A^{-T}\theta|$, and the spherical Jacobian of $T_A$ is $|\det A|^{-1}|A^{-T}\theta|^{-d}$. Consequently $X_{AK}\circ T_A=|\det A|^{-2}X_K$, the cone probability measure pushes forward, and $Y$ and logarithmic tangent variations are invariant under pullback. This proves the claims.\end{proof}
For $b=1$ the metric is $d\mathbb E(uv)$ and dissipation is $-d\mathbb E(Y-1)^2$. More generally $\mathcal J_r=\mathbb E|Y-1|^r$ ($r>0$) is a linear-invariant ellipsoid diagnostic. The unnormalized gradient metric is $d\mathbb E[W_b(X)uv]/\mathbb E X$ with $c=(\mathbb E X^b)^{1/b}$; it scales by $|\det A|^{2b}$.
\subsection{Second variation and transverse rigidity}
Use normalized spherical averages $\langle\cdot\rangle$. For $h=1+\epsilon f$ with even smooth $f$, the radial function is $1+\epsilon f-\epsilon^2|\nabla f|^2/2+O(\epsilon^3)$, obtained by minimizing $h(\theta)/(n\cdot\theta)$ near $\theta=n$. Expanding the radial volume and the polar volume gives
\begin{equation}\mathcal V=\frac d2\epsilon^2[\langle|\nabla f|^2\rangle-2d(\langle f^2\rangle-\langle f\rangle^2)]+O(\epsilon^3).\end{equation}
Indeed the normalized volume coefficients are $d\langle f\rangle$ and $d(d-1)\langle f^2\rangle/2-d\langle|\nabla f|^2\rangle/2$, while the polar coefficients are $-d\langle f\rangle$ and $d(d+1)\langle f^2\rangle/2$. Multiplying and taking the negative logarithm gives the formula.
The linearization of $X$ is $-(\Delta_S+2d)f$, and that of $Y$ subtracts its mean. Thus on the zero-mean tangent space the flow linearizes to $b(\Delta_S+2d)f$. The even spherical harmonics of degree $\ell$ have stiffness $d(\ell-2)(\ell+d)$ for $\ell\ge2$. Degree two is tangent to the fixed-volume ellipsoid orbit, and degree zero corresponds to scale. The transverse even degrees $\ell\ge4$ have positive stiffness. On a fixed transverse direction let $L=-\Delta_S-2d$; then $\mathcal J_2=\epsilon^2\|Lf\|_2^2+O(\epsilon^3)$ and $\mathcal V=d\epsilon^2\langle f,Lf\rangle/2+O(\epsilon^3)$. Since the lowest transverse eigenvalue is $2(d+4)$, one obtains $\mathcal J_2\ge4(d+4)\mathcal V/d+O(\epsilon^3)$ along each fixed smooth direction.
\subsection{Finite-dimensional inertial and dissipative models}
Choose a smooth fixed-volume transverse family $h_q$, $q\in\R^k$, through the ball, with injective tangent map in degrees at least four. Such families exist by taking small finite harmonic perturbations and rescaling volume; positivity of $Q_h$ persists in a neighborhood. Restrict the gradient metric to the family, obtaining $G_{AB}$. The projected gradient flow is defined by this induced metric, not by assuming the full flow preserves the family. An alternative inertial model is
\begin{equation}D_\lambda\dot q+\gamma\dot q=-\operatorname{grad}_G\mathcal V,\qquad E=\tfrac12G(\dot q,\dot q)+\mathcal V.\end{equation}
Metric compatibility gives $\dot E=-\gamma G(\dot q,\dot q)$. For $\gamma\ge0$ sufficiently small initial energy confines the trajectory to a compact neighborhood of the strict minimum, since the Hessian is positive definite there. Smooth ODE continuation gives global forward existence in this neighborhood. For $\gamma>0$, LaSalle's invariance principle gives convergence to $(0,0)$: the zero-dissipation set has $\dot q=0$, and its only invariant point in a sufficiently small neighborhood is the unique critical point. For orthonormal harmonic coordinates the squared linear frequencies are $b(\ell-2)(\ell+d)$. The evolution parameter is not identified with physical time by the algebra.
\subsection{Global shape diagnostics and normalization}
Let $D=\log d_{BM}(K,B^d)$, where the distance uses linear maps and centered inclusions. Normalizing so $B^d\subset AK\subset e^D B^d$ (or taking arbitrarily close inclusions) yields $VV^\circ\ge e^{-dD}\omega_d^2$, hence $0\le\mathcal V\le dD$. Conversely $\mathcal V\to0$ implies $D\to0$: John normalization gives compactness of the bodies in the Hausdorff topology, volume and polar volume are continuous there, and every limit with zero deficit is an ellipsoid. This is qualitative, not a reverse rate. After suitable linear normalization the characteristic functions and their velocity derivatives converge on compact interior sets by the earlier approximation estimates.
For a general proper cone and $e$ in its interior, let $K_e=\{\ell\in C^*: \ell(e)=1\}$ and translate this affine section by its Santal\'o point $s_e$. Its volume product is independent of the chosen affine coordinates. The supremum over $e$ of the negative logarithmic normalized volume product is a cone invariant, nonnegative and zero exactly for Lorentz cones (by the general Santal\'o inequality and its equality case). It is lower semicontinuous under local convergence of nondegenerate sections, by continuity for each fixed interior $e$. An observer-augmented shape flow can evolve a centered symmetric section and reconstruct the cone by taking the positive hull of $s_e+K_\lambda$. Equivariance under simultaneous linear changes of the cone and observer follows from the preceding transformation laws. This construction does not supply a connection for position-dependent changes of frame.
\section{Nonlinear spectral field dynamics}
\subsection{Configuration metric and action}
Let $q$ range over the finite-dimensional transverse family of the preceding section, and let $\omega$ denote logarithmic scale. Write $\Phi=(\omega,q)$ and $\mathfrak F_\Phi=e^\omega F_{K_q}$. Choose the configuration metric and potential
\begin{equation} H=\alpha\,d\omega^2+A(\omega)G_{AB}(q)dq^Adq^B,\qquad P=U(\omega)+B(\omega)\mathcal V(q),\end{equation}
where $\alpha,A,B>0$ and all coefficients are smooth. Assume $U$ has a nondegenerate minimum at $\omega_0$. The shape metric here uses $b=1$. At the vacuum $\Phi_0=(\omega_0,0)$ the squared masses, in orthonormal harmonic coordinates for the shape tangent space, are
\begin{equation}m_\omega^2=U''(\omega_0)/\alpha,\qquad m_\ell^2=\frac{B(\omega_0)}{A(\omega_0)}(\ell-2)(\ell+d).\end{equation}
All are positive. These are effective model parameters, not predictions of the algebra alone.
Fix $\eta>0$ and $c=(1+\eta)^{-1}$. On the background $\widehat g=-dt^2+c^{-2}|dx|^2$, suppress the constant volume factor and use the action
\begin{equation}S=-\int\left[\tfrac12 H_{IJ}(\Phi)\widehat g^{\mu\nu}\partial_\mu\Phi^I\partial_\nu\Phi^J+P(\Phi)\right]dt\,dx.\end{equation}
Its Euler--Lagrange equations are
\begin{multline*}
\Phi^I_{tt}-c^2\Delta_x\Phi^I+\Gamma^I_{JK}(\Phi)
(\Phi_t^J\Phi_t^K-c^2\nabla\Phi^J\cdot\nabla\Phi^K)\\+H^{IJ}\partial_JP=0.
\end{multline*}
Indeed the variation of the kinetic metric combines with the differentiated kinetic term to give the Levi-Civita connection of $H$. For smooth decaying solutions the conserved energy is
\begin{equation}E=\int\left[\tfrac12 H(\Phi_t,\Phi_t)+\tfrac{c^2}{2}\sum_a H(\partial_a\Phi,\partial_a\Phi)+P(\Phi)-P(\Phi_0)\right]dx.\end{equation}
Pair the equation with $H\Phi_t$, use metric compatibility, and integrate the spatial divergence. In a sufficiently small configuration neighborhood this energy controls the $H^1\times L^2$ norm of the perturbation, but in three spatial dimensions does not control its supremum norm.
\subsection{Causal compatibility and alternative propagation}
Smoothness of the finite shape family gives $h_{K_q}(v)\le(1+L|q|)|v|$ near zero. Thus $|q|\le\eta/L$ implies that the background future cone lies inside the spectral cone. The scale does not affect this inclusion. Finite propagation for the semilinear system follows from the usual wave energy identity on backward cones (the smooth lower-order terms are locally Lipschitz in the field and its first derivatives).
A different model uses $r_\delta(q)=1+L\sqrt{|q|^2+\delta^2}$ and $\widehat g_q=-dt^2+r_\delta(q)^2|dx|^2$, with the volume factor $\sqrt{-\det\widehat g_q}$ included in the action. Its principal symbol is $H_{IJ}\widehat g_q^{\mu\nu}\xi_\mu\xi_\nu$; the remaining terms have at most first derivatives of the field. Standard local quasilinear hyperbolic theory applies for sufficiently regular data in the admissible region. This cone is safe but slower than the vacuum spectral cone. The global semilinear estimates below do not apply to this alternative model. In particular no smooth scalar radius $r(q)$ with $r(0)=1$ can majorize the support radius along a two-sided direction $h=1+qY_4+O(q^2)$: its derivative would have to be at least $\max Y_4$ and at most $\min Y_4$ simultaneously.
\subsection{Small-data vacuum stability in three spatial dimensions}
\begin{proposition}[Conditional effective field stability: provisional analytical result]
For the fixed-background model, assume smooth configuration coefficients and a positive definite potential Hessian at the vacuum. For smooth initial perturbations supported in a fixed ball, sufficiently small in $H^{N+1}\times H^N$, with $N\ge10$, the vacuum solution is global, stays in the admissible neighborhood, and scatters in energy to a solution of the linearized massive system. The smallness threshold may depend on the support radius, coefficients and causal margin.
\end{proposition}
\begin{proof}[Proposed proof]
Rescale spatial coordinates by $y=x/c$ and use normal coordinates $u$ for $H$ at the vacuum, diagonalizing the positive mass matrix. The system becomes
\begin{equation} (\partial_t^2-\Delta_y+m_I^2)u^I=N^I(u,\partial u),\qquad N=O(|u|^2)+O(|u||\partial u|^2).\end{equation}
The derivative term has a vanishing coefficient at the origin because the connection vanishes in normal coordinates. Local existence follows by standard semilinear wave iteration in the indicated Sobolev spaces. Finite propagation confines support to $|y|\le t+R$. Choose $T=t+T_0$, $T_0>R+1$, and $\delta=T_0-R$. On hyperboloids $s^2=T^2-|y|^2$, the support satisfies $T\le(s^2+\delta^2)/(2\delta)$. For a scalar component $w$, the flux energy is
\begin{equation}E_m(s,w)=\int\left[(s/T)^2w_T^2+\sum_a|(\partial_a+y_a\partial_T/T)w|^2+m^2w^2\right]dy.\end{equation}
Let $Z$ consist of translations and boosts $T\partial_a+y_a\partial_T$, which commute with the massive operator, and put $Y_N^2=\sum_{I,|\beta|\le N}E_{m_I}(s,Z^\beta u^I)$. The energy identity and Cauchy--Schwarz give $Y_N'\le C\sum_{I,|\beta|\le N}\|Z^\beta N^I\|_2$ in the integrated sense. The hyperboloidal Sobolev inequality, obtained by applying the rescaled local three-dimensional Sobolev inequality on balls of radius comparable to $T$ on the hyperboloid (boosts restrict to $T$ times tangential coordinate derivatives), gives
\begin{equation}|Z^\beta u|+|\partial Z^\beta u|\le C T^{-3/2}Y_N,\qquad |\beta|\le N-3.\end{equation}
The mass terms control unweighted $L^2$ norms of commuted fields and, by including translations, derivatives up to order $N-1$. In a differentiated nonlinear product at most one factor needs a top-order $L^2$ estimate; the remaining factors are bounded by the displayed Sobolev estimate and smooth composition estimates. For clarity, write the smooth nonlinearities as $u^Ju^K B_{JK}(u)$ and $u^J A_{JKL}(u)\partial u^K\partial u^L$, with smooth coefficient functions. After the chain and Leibniz rules, each term has at least two field factors in the first case and three in the second. Commutators of boosts with translations are constant linear combinations of translations. Assign each factor its number of commutations, counting the explicit derivative separately. At most one factor can have more than $N-3$ commutations, since $2(N-2)>N$ for $N\ge10$. Place a factor of maximal order in $L^2$ and all others in $L^\infty$. An explicitly differentiated factor with at most $N-1$ commutations is controlled in unweighted $L^2$ by the mass term of a translated field. Additional undifferentiated factors from differentiating the coefficients are bounded using $T^{-3/2}Y_N$ on the small-data bootstrap. The only derivative-loss candidate is $O(u)\partial Z^Nu\,\partial u$. Use the weighted energy on $(s/T)\partial Z^Nu$ and the bound $(T/s)|u||\partial u|\le C s^{-3}Y_N^2$. Consequently
\begin{equation}\sum_{I,|\beta|\le N}\|Z^\beta N^I\|_2\le C(s^{-3/2}Y_N^2+s^{-3}Y_N^3).\end{equation}
All constants are uniform in a small coordinate neighborhood. We use a bounded-height spacelike foliation on each bounded hyperboloidal time interval. In the support region $T-r\ge\delta$, introduce a smooth spacelike foliation by graphs $T=\sqrt{s^2+r^2}$ for $r\le R_s+1$, where $R_s=(s^2-\delta^2)/(2\delta)$, and flatten each graph outside a larger radius. On any bounded interval of $s\ge T_0$ the flattening can be chosen with uniformly bounded derivatives and slope strictly below one: choose a common radius larger than the maximum $R_s+1$, and smoothly decrease the radial derivative to zero beyond that radius. The graphs remain ordered by choosing the radial derivative cutoff independent of $s$, for example by taking $T=s+\int_0^r\chi(\rho)\rho/\sqrt{s^2+\rho^2}\,d\rho$ with $0\le\chi\le1$. Their $s$ derivative is at least $s/\sqrt{s^2+r^2}>0$ on the transition region and is constant beyond it. These graphs are Cauchy surfaces, coincide with the hyperboloids throughout the possible support, and have uniformly spacelike slopes on each bounded interval. Finite propagation from the original data implies zero data on the exterior portion. The same conclusion holds when continuing from an intermediate graph, by transitivity of the Minkowski causal relation.

Initialization on $s=T_0$ requires only a fixed finite ordinary time interval: on the support $T\le(T_0^2+\delta^2)/(2\delta)$. The flattened initial graph has bounded height, so the ordinary local energy estimate and sufficiently small data provide a solution on its entire height range. The commuted initial flux is $O(\varepsilon^2)$, since boosts have bounded coefficients there and time derivatives are recovered recursively from the equation. On a bounded $s$ interval, changing coordinates to the flattened graphs gives a uniformly strictly hyperbolic semilinear system with smooth bounded coefficients. The flux controls the $H^{N+1}\times H^N$ data norms on these graphs: tangential derivatives are bounded combinations of translations and the normal derivative is controlled by the positive flux quadratic form. For this local iteration one freezes the smooth lower-order source at the preceding iterate and solves the linear wave equation in the graph coordinates. On each bounded graph interval the principal coefficients are fixed, smooth and uniformly hyperbolic. The linear energy estimate and the Sobolev algebra property of $H^N(\R^3)$ bound the source in $H^N$ by a locally bounded function of the $H^{N+1}\times H^N$ norm. The difference of two sources is locally Lipschitz in the same norms, since the source contains at most first derivatives. Integration over a sufficiently short interval gives both an invariant norm ball and a contraction. This local energy iteration gives a lifespan bounded below in terms of these norms, the coefficient bounds, and the distance to the boundary of the configuration chart. Thus bounded flux and a compact configuration range imply continuation across any finite $s$. No uniform-in-$s$ lower bound on the local lifespan is needed.

On the full hyperboloids, the integrated inequality is $Y_N(s)\le C_0\varepsilon+C\int_{T_0}^s(\sigma^{-3/2}Y_N^2+\sigma^{-3}Y_N^3)\,d\sigma$. Under $Y_N\le2C_0\varepsilon$ the integral is bounded by $C'(\varepsilon^2+\varepsilon^3)$ independently of $s$. Choose $\varepsilon$ so this is at most $C_0\varepsilon/2$ and the pointwise bound remains strictly inside the configuration chart. Continuity and continuation close the bootstrap. Every point of the future support belongs to a finite hyperboloid or to the bounded initialization region; hence the solution is global and $|u|+|\partial u|\le C\varepsilon(1+t)^{-3/2}$.
For scattering, the ordinary spatially commuted massive energy $\mathcal E_k$ at $k\le N-1$ satisfies $\mathcal E_k'\le C(a+a^2)\mathcal E_k$ with $a=\|u\|_\infty+\|\partial u\|_\infty$, by the ordinary Sobolev product and composition estimates. The integrability of $a$ yields uniform energy bounds. In particular $\|N(t)\|_2\le C\varepsilon^2(1+t)^{-3/2}$. The Duhamel integral in the linear energy space converges as its upper limit tends to infinity, giving a free massive solution with energy-norm difference $O(\varepsilon^2(1+t)^{-1/2})$. Finally choose the initial smallness so that the pointwise bound on $q$ lies below $\eta/L$. This proves causal safety and the asserted stability.
\end{proof}
The proof uses classical hyperboloidal energy and Sobolev estimates \cite{lefloch}. The continuation argument uses local energy iteration on the flattened foliation. No mass nonresonance assumption is used. On compact subsets of vacuum timelike velocities, smooth parameter dependence gives convergence of $\mathfrak F_\Phi$, its fundamental tensor and Cartan tensor in every fixed velocity $C^k$ norm, uniformly in space, at rate $O(\varepsilon(1+t)^{-3/2})$. This does not assert convergence of arbitrary base derivatives. In the joint limit $\eta\to0$ with $\varepsilon=o(\eta)$, the rescaling $y=x/c$ has uniformly bounded distortion, and the safe propagation speed tends to the vacuum speed. This is not exact cone matching for finite nonzero perturbations.
\subsection{Linear finite-mode comparison}
For a fixed finite harmonic family the linearized field equations are independent massive Klein--Gordon equations. Their spatially differentiated energies are conserved. Sobolev embedding at order above $d/2$ therefore keeps small linearized shape data in the region $Q_h>0$ when the support function is reconstructed from those coordinates. This is a linear model, distinct from the nonlinear theorem and from infinite-dimensional shape evolution.
\section{Matter coupling and spectral response}
\subsection{Global particle Hamiltonian}
Let $m>0$ and $D_q=\{v:h_{K_q}(v)<1\}$, a bounded convex velocity domain. In coordinate time the particle Lagrangian is $L=-m\mathfrak F_\Phi(1,v)$. Define
\begin{equation}\mathcal H(\Phi,p)=\sup_{v\in D_q}\{p\cdot v+m\mathfrak F_\Phi(1,v)\}.\end{equation}
\begin{theorem}For each admissible configuration the velocity Legendre map $v\mapsto D_v L$ is a smooth diffeomorphism onto $\R^d$. The Hamiltonian is smooth locally in $(\Phi,p)$ and satisfies $D_p\mathcal H=v$ and $\partial_I\mathcal H=m\partial_I\mathfrak F_\Phi(1,v)$.
\end{theorem}
\begin{proof}Strict transverse concavity of the characteristic functional implies positive definiteness of $D_v^2L$. Extend the functional continuously by zero on the boundary. The objective attains a maximum on the compact closure. To exclude a boundary maximizer $w_0=(1,v_0)$, let $e=(1,0)$, $w_\epsilon=(1-\epsilon)w_0+\epsilon e$, and $n=d+1$. Homogeneity and a change of variables in the characteristic integral give
\begin{equation}\epsilon^n Z(w_\epsilon)=\int_{C^*}e^{-\ell(e)}e^{-(1-\epsilon)\ell(w_0)/\epsilon}\,d\ell\longrightarrow0.\end{equation}
Indeed the second exponential tends to zero almost everywhere, since the hyperplane $\ell(w_0)=0$ has measure zero, and the first exponential is integrable. Hence $F(w_\epsilon)/\epsilon\to\infty$, whereas the change in the linear objective is only $O(\epsilon)$. The maximizer is interior and unique by strict concavity. The inverse function theorem proves smoothness and the envelope identities follow by differentiation at the stationary point.
\end{proof}
\subsection{Collisionless matter and energy exchange}
For a nonnegative phase-space density $f(t,x,p)$ use the canonical transport equation
\begin{equation}\partial_t f+\nabla_p\mathcal H\cdot\nabla_x f-\nabla_x\mathcal H\cdot\nabla_p f=0,\qquad J_I=\int f\partial_I\mathcal H\,dp.\end{equation}
Add $-H^{IJ}J_J$ to the right-hand side of the field equation. This is a model choice corresponding to the particle action, not a consequence of spectral duality alone.
\begin{proposition}Smooth decaying solutions conserve particle number and total energy $E_{\rm field}+\iint f\mathcal H\,dx\,dp$.
\end{proposition}
\begin{proof}The phase-space Hamiltonian vector field has zero divergence by equality of mixed partial derivatives. Integration gives number conservation. Integration by parts in the transport equation gives $d\iint f\mathcal H/dt=\int J_I\partial_t\Phi^I dx$, since the Poisson bracket of the Hamiltonian with itself vanishes. Pairing the sourced field equation with $H\Phi_t$ gives the negative of this exchange term.\end{proof}
At the ball $\mathcal H=\sqrt{|p|^2+m^2e^{2\omega}}$ and $J_\omega=\int fm^2e^{2\omega}/\mathcal H\,dp$.
\subsection{Local existence: provisional energy iteration}
For $d=3$, take integer $s\ge5$, field perturbation data in $H^{s+1}\times H^s$, and compactly supported $f_0\in H^s(\R^6)$. Assume the configuration range stays in a compact admissible neighborhood. The following proposed energy iteration is supplemented by the strong-continuity argument in the appendix. The full analytical argument is retained for scrutiny; it is not used as an independently verified foundation of the algebraic or geometric results.
On bounded momentum sets all derivatives of the Hamiltonian are smooth and bounded on compact configuration ranges. The transport coefficients depend on $\Phi$ and $\nabla_x\Phi$, so their localized $H^s$ norms are controlled by $\|\Phi-\Phi_0\|_{H^{s+1}}$ and their Lipschitz norms by Sobolev embedding. Localization can be performed on a fixed enlarged phase-space support: the spatial speed is bounded and $|\dot p|\le C\|\nabla_x\Phi\|_\infty$. Differentiated transport energy estimates and the Sobolev product inequality give $d\|f\|_{H^s}/dt\le C_R\|f\|_{H^s}$ on a ball of radius $R$ in the indicated norms. Cauchy--Schwarz in bounded momentum support and composition estimates give $\|J\|_{H^s_x}\le C_R\|f\|_{H^s_{x,p}}$. The wave energy estimate therefore closes without loss of derivatives. Freeze the coefficients and sources at the preceding iterate; the same bounds give a uniform short time interval. In the norm one derivative lower, differences satisfy $D_{j+1}(t)\le C_R\int_0^t(D_{j+1}+D_j)(\tau)d\tau$, because coefficient differences involve at most one field derivative and multiply a bounded higher-norm iterate. Gronwall and small time give contraction. Weak compactness preserves the higher bounds. This establishes the lower-norm limit and uniqueness; the appendix upgrades its time regularity. No global coupled stability is asserted.
\subsection{Static matter-induced deformation}
For a prescribed homogeneous momentum distribution $f_0$ of compact support, work with energy density (or a spatial torus). The effective potential is $P_\lambda=P+\lambda\int f_0\mathcal H\,dp$. The implicit function theorem at the nondegenerate vacuum yields a unique nearby critical point
\begin{equation}\Phi_\lambda=\Phi_0-\lambda(D^2P(\Phi_0))^{-1}J(\Phi_0)+O(\lambda^2).\end{equation}
Its Hessian remains positive. If the shape family is rotationally equivariant, contains no trivial shape representation, and $f_0$ is isotropic, uniqueness forces the shape component to remain zero; the scale may shift. This is a static statement for prescribed matter, not stability of the coupled evolution.
\subsection{Harmonic susceptibility}
Let the first support variation be an even spherical harmonic $Y_\ell$ of degree $\ell\ge2$. The radial variation agrees to first order. With normalized spherical measure $d\sigma$, the first variation of the normalized characteristic integral at the ball is
\begin{equation}\delta I=d\int Y_\ell(\theta)(1+v\cdot\theta)^{-(d+1)}d\sigma(\theta).\end{equation}
The normalization has zero first variation because $Y_\ell$ has zero mean. Funk--Hecke diagonalization gives $\delta F=a_\ell(r)Y_\ell(\widehat v)$, where
\begin{equation}a_\ell(r)=-\frac d{d+1}(1-r^2)^{(d+2)/2}\lambda_\ell(r),\quad r=|v|<1.\end{equation}
Here $\lambda_\ell$ is the eigenvalue of the integral kernel $(1+r\widehat v\cdot\theta)^{-(d+1)}$. For the monomial kernel of degree $k$, its eigenvalue on degree $\ell$ vanishes unless $k=\ell+2j$, $j\ge0$, in which case it equals
\begin{equation}\frac{k!}{2^k j!(d/2)_{\ell+j}}.\end{equation}
To see this, represent the harmonic as a homogeneous harmonic polynomial and integrate the product against a standard Gaussian. Wick pairings internal to the harmonic vanish by tracelessness; the surviving pairings pair its $\ell$ indices with monomial indices, then pair the remaining $2j$ indices. Dividing by the Gaussian radial moment $2^{\ell+j}(d/2)_{\ell+j}$ gives the stated coefficient. The convergent binomial series now yields
\begin{equation}\lambda_\ell(r)=(-1)^\ell\sum_{j\ge0}\binom{d+\ell+2j}{\ell+2j}\frac{(\ell+2j)!r^{\ell+2j}}{2^{\ell+2j}j!(d/2)_{\ell+j}}.\end{equation}
All terms have the same sign for $0<r<1$. In particular for even degree,
\begin{equation}a_\ell(r)=-\frac{d(d+1)_\ell}{(d+1)2^\ell(d/2)_\ell}r^\ell+O(r^{\ell+2}).\end{equation}
In $d=3$ the coefficients for degrees $2,4,6$ are respectively $1,2/3,48/143$. The degree-two mode is an ellipsoid direction, not a transverse massive shape mode. At the vacuum $v(p)=p/\sqrt{|p|^2+m^2e^{2\omega_0}}$, so the source in a normalized harmonic direction is
\begin{equation}J_\ell=me^{\omega_0}\int f_0(p)a_\ell(|v(p)|)Y_\ell(\widehat p)\,dp.\end{equation}
For an included transverse harmonic coordinate, the static displacement is $q_{\ell,*}=-\lambda J_\ell/[B(\omega_0)d(\ell-2)(\ell+d)]+O(\lambda^2)$. For fixed degree and bounded total density supported at speeds at most $r\ll1$, the leading displacement is suppressed by $r^\ell$. No uniform-in-degree estimate is claimed.
\section{Actual spectral realizations and approximation complexity}
\subsection{Universality of finite-dimensional sections}
\begin{theorem}If the compact spectrum $\Delta$ is infinite, every compact convex body $K\subset\R^d$ is a Hausdorff limit of convex hulls of maps whose coordinates are finite rational linear combinations of logarithmic spectral observables. Conversely, a finite spectrum cannot have this approximation property in dimension two.
\end{theorem}
\begin{proof}Choose a finite $\epsilon$-net $p_1,\ldots,p_N$ in $K$ and distinct points $\phi_i$ in the spectrum. Compact Hausdorff normality gives continuous nonnegative functions $w_i$ summing to one with $w_i(\phi_j)=\delta_{ij}$: choose disjoint neighborhoods and bump functions, assigning the unused weight to the first function. The map $G=\sum_i w_i p_i$ has convex hull exactly $\operatorname{conv}\{p_i\}$. Approximate its coordinates uniformly using Theorem~\ref{completion}. The support-function estimate transfers the error to the convex hull. If the spectrum has $N$ points, every image hull has at most $N$ vertices. The set of such hulls inside a fixed bounded ball is compact, by compactness of the space of ordered $N$-tuples, and does not contain the disk.
\end{proof}
The result concerns finite linear combinations of logarithms, not the realization of arbitrary prescribed observables by a single tensor. In the completed function system any proper cone can be represented by evaluation on its compact normalized dual section. This universality is also a selection obstruction: the algebraic completion alone does not single out a particular finite-dimensional spacetime.
\subsection{Fixed-order complex tensor realization}
\begin{theorem}The spectrum of the semiring of complex three-party tensors admits a continuous surjection onto $[0,1]$. Consequently every compact convex body in any finite dimension is approximable by finite logarithmic probes of three-party tensors, and is exactly realizable in the completed function space.
\end{theorem}
\begin{proof}Let $E=(e_1\otimes e_1+e_2\otimes e_2)\otimes e_1$. The universal spectral points $F_\theta$ of Christandl, Vrana and Zuiddam \cite{cvz}, indexed by probability weights on the three parties, satisfy $\log_2 F_\theta(E)=\theta_1+\theta_2$. Indeed the third marginal is pure throughout the local orbit, while the first two have entropy at most one, attained simultaneously by the displayed tensor after normalization. Thus the continuous evaluation $\phi\mapsto\log_2\phi(E)$ attains every value in $[0,1]$ and takes no values outside it by restriction between the unit and the rank-two diagonal tensor. Apply the preceding universality theorem and the interval-surjection construction below.
\end{proof}
Here the entropy functionals are used solely as algebraic spectral points; no quantum physical postulate is imposed. Fixed order means three parties, not bounded local dimensions or bounded tensor rank. Exact realization is asserted only in the completion.
\subsection{Explicit tensor probes}
Consider the usual restriction preorder on complex multipartite tensors with $k+2$ parties. Let $E_i$ be a rank-two maximally correlated pair between party zero and party $i$, with all other parties trivial, for $1\le i\le k$. Each spectral evaluation satisfies $1\le\phi(E_i)\le2$, by restriction between the unit and the rank-two diagonal tensor. Define $u_i=2\log_2\phi(E_i)-1$. Flattening ranks across bipartitions are multiplicative under tensor product, additive under direct sum, and monotone under restriction. By placing party zero on one side and choosing independently the side of each leaf, these spectral points realize every sign vector of the cube $[-1,1]^k$. The extra party permits a nontrivial bipartition even when all leaves are on the same side. Hence the convex hull of the image of $u$ is the entire cube.

For each sign vector $\sigma$ put
\begin{equation}w_\sigma(u)=\max\{0,1-\tfrac12\sum_i(1-\sigma_i u_i)\}.\end{equation}
These functions are nonnegative and their sum is at most one: writing $a_i=(1+\sigma_i u_i)/2$, the inequality $\max(0,\sum_i a_i-k+1)\le\prod_i a_i$ follows from the union bound for independent Bernoulli events, and the products sum to one over signs. Given a polytope with vertices $p_1,\ldots,p_M$, choose $2^k\ge M$ and distinct signs $\sigma_j$. For any $p_0$ in the polytope the map $p_0+\sum_j w_{\sigma_j}(p_j-p_0)$ takes values in the polytope and attains all its vertices. Each affine expression inside the maximum is a logarithmic ratio $\log_2(\phi(A)/\phi(B))$ of actual tensor products of the $E_i$ and integer diagonal tensors. Replacing its positive part by
\begin{equation}w_{\sigma,N}=N^{-1}\log_2\frac{\phi(A^{\otimes N}\oplus B^{\otimes N})}{\phi(B^{\otimes N})}\end{equation}
incurs uniform error at most $1/N$. The resulting convex hull error is at most $N^{-1}\sum_j|p_j-p_0|$ (where $N$ is the tensor-power parameter). This is a constructive approximation using actual tensors, with the number of parties allowed to grow.

For the cube itself, the cone is $t\ge\|x\|_1$ and its characteristic integral is
\begin{equation}Z(t,x)=\int_0^\infty e^{-st}\prod_{i=1}^d\frac{2\sinh(sx_i)}{x_i}\,ds,\qquad Z(1,0)=2^d d!,\end{equation}
with the continuous interpretation at $x_i=0$. For $d=2$, integrating the product of hyperbolic sines gives
\begin{equation}F(t,x,y)^3=\frac{[t^2-(x+y)^2][t^2-(x-y)^2]}{t}.\end{equation}
This supplies an explicit non-Lorentzian characteristic geometry.
\subsection{Directional complexity}
Let $P=\operatorname{conv}\{u_1,\ldots,u_k\}$ with $u_i\in S^{d-1}$. Then $d_H(P,B)\le\epsilon$ iff spherical caps of angular radius $\arccos(1-\epsilon)$ centered at the $u_i$ cover the sphere. Indeed $h_P(\theta)=\max_i\theta\cdot u_i$. For $d\ge2$ and small $\epsilon$, cap area is comparable to $\epsilon^{(d-1)/2}$ by polar integration. The area bound gives a lower bound on $k$, and a maximal separated net with disjoint half-radius caps gives the matching upper bound. Thus $k_{\min}=\Theta_d(\epsilon^{-(d-1)/2})$. In dimension three each cap has normalized area $\epsilon/2$, giving $k\ge2/\epsilon$.

The soft maximum $N^{-1}\log\sum_i e^{N u_i\cdot x}$ differs from $h_P(x)$ by a number in $[0,\log k/N]$. On the unit sphere its error relative to the ball support is at most $\max(\epsilon,\log k/N)$. Therefore $N=O(\epsilon^{-1}\log(1/\epsilon))$ suffices with the preceding choice of $k$. This function is not homogeneous; nor are arbitrary real linear exponents necessarily individual tensor observables. These are directional approximation bounds, not lower bounds on general tensor complexity.
\section{Classical spacetime recovery and structural limits}
If $K_x=A_x B$ for a smooth invertible matrix field $A_x$, the characteristic metric in the chosen frame is
\begin{equation}\mathfrak F_x(t,\xi)^2=a(x)^2(t^2-|A_x^T\xi|^2).\end{equation}
Thus it is a Lorentzian metric, with fundamental tensor $a^2\operatorname{diag}(-1,A_xA_x^T)$. Every time-oriented Lorentzian metric admits such a description locally in an adapted frame, by smooth orthonormal frames. This is a geometric representation, not a derivation of a smooth manifold or its dimension from tensor conversion. The cone determines only a conformal class; the reference and scale are additional data. For the spatially flat conformal metric $g=a(\eta)^2\operatorname{diag}(-1,1,1,1)$, direct conformal curvature transformation gives $R=6a''/a^3$ in the usual curvature convention.

For comparison, varying only the conformal scale in the Einstein--Hilbert action with cosmological constant and conventional matter stress tensor gives the trace equation $R-4\Lambda=-\kappa T$. With $g=a^2\bar g$ and $R=a^{-2}(\bar R-6a^{-1}\bar\Box a)$, this is
\begin{equation}\bar\Box a=\tfrac16\bar R a+\tfrac16(\kappa T-4\Lambda)a^3.\end{equation}
It is not the full Einstein system and is not implied by the spectral field action above. A fixed global logarithmic difference is exact and sums to zero around closed chains; nontrivial spacetime curvature requires additional local geometric structure. Neither quantum theory nor empirical gravitational predictions are assumed in this manuscript.

\section{Limitations and open problems}
In particular, finite-dimensional transverse stability does not prove global convergence of arbitrary convex-body flows. Fixed-background field dynamics do not establish generally covariant gravitational dynamics. The existence of a canonical finite-dimensional selection for a specific tensor spectrum, exact finite-probe Lorentz realization, and the physical identification of conversion order with causality remain open in this framework. No claim of empirical validation or complete historical coverage is made. The global vacuum and coupled local regularity arguments are included as provisional analytical results pending independent technical verification; the foundational algebraic and geometric constructions do not depend on them.

\section{Conclusion}
ASTS provides a common mathematical language for asymptotic conversion, convex causal geometry, characteristic proper time and effective dynamics. The reconstruction and realization results explain the breadth of the geometric representation, while the reduction and propagation obstructions constrain its Lorentzian specialization. The dynamical models illustrate how additional choices can turn this geometry into an evolution problem and a matter-coupled system. The central open question is which algebraic sectors and dynamical principles, if any, describe physical spacetime. This distinction between representation, selection and physical identification defines the scope of the foundational framework and the direction of its further development.

\appendix
\section{Supplementary algebraic and geometric results}
\subsection{Intrinsic order-unit completion}
Let $M$ be the multiplicative monoid of nonzero asymptotic equivalence classes. Its embedding into strictly positive continuous functions makes it cancellative. Its Grothendieck group embeds into $C(\Delta,\R)$ by $[A,B]\mapsto X_A-X_B$: equality of two differences is equivalent by duality to mutual asymptotic comparison of the cross products. Rationalization is injective because this group is torsion free. On its rationalization use the pointwise positive cone and order unit $X_2$. The order-unit norm is $\inf\{r\in\mathbb Q_{>0}:-rX_2\le f\le rX_2\}=\|f\|_\infty/\log 2$. Theorem~\ref{completion} identifies its completion with $C(\Delta,\R)$, including the closed positive cone: positive continuous functions can be approximated by rational group elements and shifted upward by arbitrarily small rational multiples of $X_2$. This construction uses only the asymptotic quotient, not the original finite preorder.
\subsection{Homogeneous cones and matrix examples}
For an automorphism $L$ of $C$, the characteristic proper time with fixed reference obeys $F(Lv)=|\det L|^{1/n}F(v)$. If the automorphism group acts transitively on the interior, this covariance and normalization at $e$ uniquely determine $F$: write $v=Le$ and apply the covariance. This is conditional uniqueness, not uniqueness among all concave homogeneous functions.
For the cone of real symmetric positive definite $k\times k$ matrices, take $e=I$ and $n=k(k+1)/2$. Congruence $X\mapsto AXA^T$ has determinant in absolute value $|\det A|^{k+1}$ on the symmetric matrix space. For diagonal positive $A$ this follows by multiplying the factors $a_i^2$ on diagonal entries and $a_i a_j$ on off-diagonal entries; orthogonal congruence is an isometry and singular value decomposition proves the general formula. Taking $A=X^{1/2}$ yields $F(X)=(\det X)^{1/k}$.
For the positive orthant at $v=(1,\ldots,1)$, the exponential measure has independent unit exponential coordinates, so $H=I$, $b=\mathbf 1$, and $T_{ijk}=2$ if all indices coincide and zero otherwise. The tensor $\mathcal A$ has entries $2\delta_{ij}\delta_{jk}-2(\delta_{ij}+\delta_{ik}+\delta_{jk})/n+4/n^2$. Squaring and summing over the three index patterns (all equal, exactly two equal, all distinct) gives $\|\mathcal A\|_H^2=4(n-1)(n-2)/n$. Diagonal automorphisms act transitively, so the invariant has this value everywhere. In dimension four the bounded diagnostic is $6/7$; the fundamental tensor at the reference has eigenvalues $-1/4$ once and $1/4$ three times.
\subsection{Projection comparison and certified order}
For symmetric full-dimensional $K$, the affine function space has norm $|a|+h_K(x)$. If $B\subset LK\subset rB$, the corresponding affine norm is between the Euclidean affine norm and $r$ times that norm. Absolute projection constants therefore differ by at most a factor $r$: compose projections with the isomorphism and its inverse, using the embedding-independent definition of the absolute projection constant. In particular $\Pi_d/r\le\Pi(K)\le r\Pi_d$. Here $\Pi(K)$ denotes the absolute projection constant, not the norm of a particular projection. The embedding-independence theorem is a classical Banach-space result; see the background on projection constants in \cite{tomczak}.
For the conversion margin $\gamma=\min(X_B-X_A)$ and its projected value $\gamma_W$, write $\epsilon=\|X_A-PX_A\|_\infty+\|X_B-PX_B\|_\infty$. The previously established estimate certifies conversion when $\gamma_W\ge\epsilon$ and certifies failure when $\gamma_W<-\epsilon$. The remaining interval is inconclusive; equality at the negative threshold does not certify failure.
\section{Scope of the analytical results}
Fixed-order universality over the complex numbers follows from the universal spectral points as proved above. The local coupled existence argument is supplemented below by strong continuity; top-norm continuous dependence is addressed in the final appendix; the vacuum global theorem now includes a flattened-foliation continuation argument, with the local iteration detailed in the proof. The algebraic duality, characteristic function, affine sphere rigidity, projection theory and hyperboloidal estimates are established mathematical ingredients and must be distinguished from the proposed effective model.

\section{Coupled evolution and regularity}
\subsection{Strong continuity of the local solution}
Write $u=\Phi-\Phi_0$ and use the product Hilbert norm
\begin{equation}\|U\|_{\mathcal X_s}=\|u\|_{H^{s+1}}+\|u_t\|_{H^s}+\|f\|_{H^s}.\end{equation}
The lower-order contraction described above yields a limit in $C([0,T];\mathcal X_{s-1})$ with a uniform $L^\infty([0,T];\mathcal X_s)$ bound. The equations pass to the limit distributionally by the lower-order strong convergence and Sobolev multiplication. Weak continuity in $\mathcal X_s$ follows from strong continuity in $\mathcal X_{s-1}$ and density of smooth test functions in the dual of $\mathcal X_s$.

For the field equation, its entire nonprincipal right-hand side belongs to $L^\infty([0,T];H^s_x)$ by the product and source estimates. It is strongly measurable (the Sobolev spaces are separable and the solution is weakly measurable). The constant-speed wave propagator and the Bochner Duhamel integral therefore give $u\in C H^{s+1}$ and $u_t\in C H^s$. This representation agrees with the distributional solution by uniqueness for the linear wave equation.

For the transport equation let $b=(\mathcal H_p,-\mathcal H_x)$, cut off outside a fixed enlarged phase-space support, and differentiate distributionally. For every multi-index $|\alpha|\le s$, $w=\partial^\alpha f$ satisfies
\begin{equation}\partial_t w+b\cdot\nabla w=g_\alpha,
\qquad g_\alpha=-\sum_{0<\beta\le\alpha}\binom{\alpha}{\beta}\partial^\beta b\cdot\nabla\partial^{\alpha-\beta}f.\end{equation}
The Sobolev commutator estimate gives $\|g_\alpha\|_2\le C(\|\nabla b\|_\infty\|f\|_{H^s}+\|b\|_{H^s}\|\nabla f\|_\infty)$, integrable on the finite interval. The cutoff is harmless because the support stays strictly inside the region where it equals one. Since $b$ is continuous in time with bounded spatial first derivatives, its flow $X(t;\tau,z)$ exists and has Jacobian bounded above and below by exponentials of $\int\|\operatorname{div}b\|_\infty$. Pullback by this flow is a strongly continuous bounded operator on $L^2$: first check compactly supported smooth functions by dominated convergence and then use density and the Jacobian bound. The characteristic formula for $w$ with source $g_\alpha\in L^1_t L^2_z$ consequently gives $w\in C_t L^2_z$. The formula is valid for the distributional solution by spatial mollification and the Lipschitz transport commutator, or equivalently by testing against the backward flow. Summing over $\alpha$ proves $f\in C H^s$. The equations also give $u_{tt}\in C H^{s-1}$ and $f_t\in C H^{s-1}$.

\subsection{Precise scope of continuous dependence}
On a common bounded high-norm ball and common compact phase-space support, the difference estimate in $\mathcal X_{s-1}$ gives
\begin{equation}\|U(t)-\widetilde U(t)\|_{\mathcal X_{s-1}}\le C_R e^{C_Rt}\|U(0)-\widetilde U(0)\|_{\mathcal X_{s-1}}.\end{equation}
This proves uniqueness and lower-norm Lipschitz dependence. It does not by itself establish continuous dependence in $\mathcal X_s$: the term $(b-\widetilde b)\cdot\nabla\widetilde f$ can contain an uncontrolled derivative of order $s+1$. The following subsection supplies the top-norm Bona--Smith smoothing argument. The distinction between time continuity of a single solution and continuity of the data-to-solution map is essential.

\subsection{Top-order continuous dependence by smoothing}
Fix a bounded set of initial data in $\mathcal X_s$, with common compact phase-space support and field values in a compact coordinate neighborhood. Work on the common short existence interval supplied by the preceding estimates. Constants below may depend on these bounds. For smooth data the same differentiated energy estimates at order $s+1$, using tame product estimates with the lower norm bounded, give
\begin{equation}\sup_{t\le T}\|U(t)\|_{\mathcal X_{s+1}}\le C_R(1+\|U(0)\|_{\mathcal X_{s+1}}).\end{equation}
Indeed the highest derivatives of the transport coefficient involve at most $s+2$ spatial derivatives of $u$, and multiply the bounded first derivative of $f$. The field source involves no derivatives of $f$ beyond the energy order. Thus the higher energy inequality is linear in the higher norm, with coefficients controlled by the common lower bound. This also permits smooth solutions to persist on the common interval.

For two solutions $U,V$, with $V$ one order smoother, the top-order difference estimate is
\begin{equation}\sup_{t\le T}\|U(t)-V(t)\|_{\mathcal X_s}\le C_R\left(\|U(0)-V(0)\|_{\mathcal X_s}+ (1+\sup_{t\le T}\|V(t)\|_{\mathcal X_{s+1}})\|U(0)-V(0)\|_{\mathcal X_{s-1}}\right).\end{equation}
To see this, write the difference transport equation with principal coefficient $b(U)$ and source $-(b(U)-b(V))\cdot\nabla f_V$. The tame product estimate bounds this source in $H^s$ by a constant times the top-order difference plus $\|U-V\|_{\mathcal X_{s-1}}\|f_V\|_{H^{s+1}}$. Here the coefficient difference in $L^\infty$ is controlled by the lower norm, and its localized $H^s$ norm by the top norm. More explicitly, on the fixed enlarged support, $b(U)$ is a smooth function of $p,u,\nabla_xu$, multiplied by a fixed cutoff. Sobolev multiplication and smooth composition on that bounded phase-space region give $\|b(U)-b(V)\|_{H^s}\le C_R\|U-V\|_{\mathcal X_s}$ and $\|b(U)-b(V)\|_\infty\le C_R\|U-V\|_{\mathcal X_{s-1}}$. The latter uses $H^{s-1}(\R^3)\hookrightarrow L^\infty$ for the spatial gradient of the field. The transport commutator is controlled because $H^s(\R^6)\hookrightarrow W^{1,\infty}$ for $s>4$. The wave difference has a locally Lipschitz source in $H^s$ with respect to the top norm. Apply the transport commutator estimate, the wave energy estimate, the preceding lower-order difference bound and Gronwall's inequality. Regularization justifies these estimates for nonsmooth $U$.

Let $J_\epsilon$ be convolution in the respective spatial variables by a smooth compactly supported even probability kernel of radius $\epsilon$. Apply it to the perturbation and velocity of the field and to the phase-space density. It preserves nonnegativity of the density and enlarges its support by at most $\epsilon$. For any fixed datum $a\in\mathcal X_s$,
\begin{equation}\|(I-J_\epsilon)a\|_{\mathcal X_s}=o(1),\quad
\|(I-J_\epsilon)a\|_{\mathcal X_{s-1}}=o(\epsilon),\quad
\|J_\epsilon a\|_{\mathcal X_{s+1}}\le C\epsilon^{-1}\|a\|_{\mathcal X_s}.\end{equation}
The first two assertions follow by dominated convergence in Fourier space, using the vanishing first moment for the second; the third follows from rapid decay of the multiplier. These little-oh bounds are uniform on compact subsets of $\mathcal X_s$, by finite nets and uniform operator bounds. Consequently, if $S_t$ denotes the local solution map, the preceding difference estimate gives
\begin{equation}\sup_{t\le T}\|S_t a-S_t J_\epsilon a\|_{\mathcal X_s}=o(1)\end{equation}
uniformly for data in a convergent sequence together with its limit. For fixed $\epsilon$, the smoothed solutions depend continuously in the top norm by the same difference estimate and the bounded higher norms. Given $a_j\to a$ in $\mathcal X_s$ with common support bounds, split $S_t a_j-S_t a$ through $S_t J_\epsilon a_j$ and $S_t J_\epsilon a$. First choose $\epsilon$ small to control the two outer differences uniformly, then send $j\to\infty$ in the middle difference. This proves continuity into $C([0,T];\mathcal X_s)$, completing the local continuous-dependence argument under the stated support and coordinate assumptions. No global coupled stability or unrestricted-support theorem follows from this argument.

\section{Additional structural consequences}
\subsection{Exact function-semiring realizations}
For a compact Hausdorff space $K$, the semiring of strictly positive continuous functions together with zero, ordered pointwise, has spectrum exactly $K$, as proved by the Jensen argument in the selection section. Its natural-number embedding has the usual order, and every nonzero function is bounded above and bounded away from zero, giving the required integer comparison bounds. For $K=S^{d-1}$, the elements $A_{t,x}(z)=\exp(t+x\cdot z)$ satisfy $A_{t,x}A_{s,y}=A_{t+s,x+y}$ and $1\le A_{t,x}$ precisely when $t\ge |x|$. This is an exact Lorentz realization in a function semiring, not an exact realization in a fixed tensor semiring. The sphere is supplied as input.
\subsection{Exact realization in the completed space}
If a compact spectrum admits a continuous surjection onto $[0,1]$, every compact convex body $K\subset\R^d$ is an exact image of a continuous map on that spectrum. Indeed a compact convex body is compact, connected and locally connected, so the Hahn--Mazurkiewicz theorem supplies a continuous surjection from the interval. Composition gives the desired map. Its coordinates belong to the completed logarithmic function space by Theorem~\ref{completion}; finite logarithmic probes need only approximate them. The interval-surjection assumption is stronger than infinitude. If the interval map onto a body with interior is Hölder of exponent $\alpha$, covering the interval by $m$ equal subintervals bounds the image volume by $C m^{1-d\alpha}$, forcing $\alpha\le1/d$. This restriction is on surjective parameterizations, not on convex hulls of images.
\subsection{Uniform approximation of continuous shape families}
Suppose a compact parameter space $P$ indexes a Hausdorff-continuous family $K_p$ of convex bodies contained in $RB$ and containing $rB$, $r>0$. The radial functions $\rho_p(\theta)$ are jointly continuous: Hausdorff error $\epsilon<r$ gives the inclusions $(1-\epsilon/r)K_p\subset K_{p'}\subset(1+\epsilon/r)K_p$. The maps $G_p(z)=\rho_p(z/|z|)z$ on the unit ball, with $G_p(0)=0$, are jointly continuous and have image $K_p$. If the spectrum surjects continuously onto the ball, compose with that fixed surjection. The resulting family of coordinate functions is compact in the uniform norm. For any tolerance, take a finite cover of the parameter space on which the functions vary by less than that tolerance, approximate a representative of each set by finite logarithmic probes, and interpolate with a continuous partition of unity. This yields a common finite probe space and continuous coefficients with uniform error across the family. The support-function bound transfers this to uniform Hausdorff error. No differentiability in the parameter, dynamical convergence of approximants, or exact finite-probe realization follows.
\subsection{Joint obstruction and interpretation}
For an exact Lorentz sector in spatial dimension three, the optimal projection theorem and the propagation rigidity theorem imply that exact quadratic proper time and exact scalar quadratic propagation can coexist, but cannot coexist with a positive unital retraction from the full spectral function space onto that sector. More precisely, for every bounded linear projection and every $\epsilon>0$ there is $0\le f\le1$ with $\|(Pf)_-\|_\infty>1/3-\epsilon$. Attainment of the supremum by an individual continuous function is not asserted. The obstruction concerns the reduction map, not the existence of Lorentz geometry itself.

\end{document}